\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage{microtype}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,66,85}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdftitle={Discrete logarithms from Diffie-Hellman with four field elements of advice},
pdfsubject={Deterministic oracle reductions in groups of known prime order}}
\setlist[enumerate]{leftmargin=1.85em,itemsep=2pt,topsep=5pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_p}
\newcommand{\R}{\mathbb R}
\newcommand{\DL}{\mathsf{DLog}}
\newcommand{\CDH}{\mathsf{CDH}}
\newcommand{\e}{\mathrm e}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries\color{ink}Discrete logarithms from Diffie--Hellman\\[3pt]
with four field elements of advice\par}
\vspace{8pt}
{\small 17 December 2026}
\end{center}
\begin{abstract}
Using the Riemann hypothesis (RH), we show that for every prime $p$ four elements of $\F$ suffice to reduce discrete
logarithms to computational Diffie--Hellman (CDH) deterministically in
worst-case polynomial time. The same advice works for every group of
order $p$, every generator and every challenge. Maurer introduced the
auxiliary-curve reduction. Zhou established the all-prime result with a
randomized reduction and at most $30\lceil\log_2 p\rceil+12$ advice bits.
We first find many squarefree
candidate orders near $p^2$. A genus-two construction realizes a suitable
order, and the choice of coordinates makes the four coefficients suffice
for the whole computation. The program makes $O((\log p)^4)$ CDH calls.
We obtain equivalence for efficient non-uniform circuit families
with polynomially many distinct prime orders per parameter. For
average-case success we require canonical, efficiently validated encodings. We describe the Lean
formalization, which takes RH as an explicit input to the forward proof.
\end{abstract}

\section{Introduction}

Let $G=\langle g\rangle$ have known prime order $p$ and write $[a]=g^a$.
The two tasks are
\[
 \DL_g([a])=a\in\F,\qquad \CDH_g([u],[v])=[uv].
\]
The group law adds hidden exponents. A CDH oracle lets us multiply them
as well. The difficulty is to recover the ordinary binary digits of an
exponent using only these operations and equality tests.

Den Boer~\cite{denboer} treated smooth $p-1$. Maurer~\cite{maurer}
used an elliptic curve over $\F$ as order-dependent advice. This
requires a sufficiently smooth order in the Hasse interval. Wolf~\cite{wolf}
and Koblitz, Menezes and Shparlinski~\cite{kms} studied genus two,
where the interval has length comparable to the three-quarter power of
its center. Zhou~\cite[Theorem~1]{zhou} used this wider interval to obtain
a randomized reduction for every prime order.

Write $\ell=\lceil\log_2 p\rceil$. We choose a cyclic auxiliary group
whose prime divisors are all of size $\asymp(\log p)^4$. Most points on
the curve then give generators. Rescaling places one above $1$ and
makes the constant coefficient serve two further purposes. It determines
a short search for a nonsquare and a list of multipliers covering every
nonzero input. This yields $4\ell$ advice bits and deterministic running
time. The query tradeoff is $O(\ell^4)$ in the worst case here versus
$O(\ell^3)$ in expectation in Zhou~\cite[Section~4.5]{zhou}.

\paragraph{Reading the formalization.}
We retain the numbering of the 14 December manuscript. Lemma~3 below is
the estimate used by the Lean proof. Lemma~9 states the operation count
actually proved. Theorem~10 has its own circuit proof. Source references
give module names and declaration lines in the accompanying snapshot.
The verification note distinguishes the standalone project from the
separate application of an RH proof reported on 16 December.

The distinction between advice and a uniform construction is central.
The proof gives a finite search for a suitable word for each order.
Its running time is outside the bound for answering a challenge.
In particular, the circuit result allows many public descriptions
sharing the same order, but the proof stores a separate word for each
distinct order.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Oracle:14~Presentation}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:51~theorem1}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:57~nonuniform}\par}\smallskip

\newpage
\section{Model and result}\label{sec:model}

A presentation supplies the group law and a bijection
$a\mapsto[a]=g^a$ from $\F$ to $G$. For a finite cyclic group of order
$p$ the powers of any generator give such a bijection. The bijection and
its inverse specify the semantics. The program only sees opaque group
elements. We write $\log$ for the natural logarithm.

\paragraph{The machine.}
A program is a fixed finite list of instructions with four bit stacks,
two group stacks, a program counter and a query counter. Instructions
push or read bits, copy or move labels, multiply or invert group elements,
branch on equality, query the designated oracle, or halt. Each transition
costs one unit. Halting is absorbing. Reading an empty bit stack has its own branch.
A missing group operand or an undefined instruction leaves the machine
stuck and cannot witness success. A forward query replaces two labels by their
CDH value. A reverse query returns a binary exponent on bit stack 2.

Initially bit stacks 0 and 1 hold the order and advice. In the forward
direction the main group stack starts with $g,[a]$, top first. Success
requires halting within budget with the binary expansion of the least
nonnegative representative of $a$ on bit stack 3. Bits are little-endian,
with zero represented by the empty list. Advice words have fixed width.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Oracle:29~Instruction}\allowbreak\enspace$\cdot$\enspace \mbox{Oracle:55~step}\allowbreak\enspace$\cdot$\enspace \mbox{Oracle:103~solvesLog}\allowbreak\enspace$\cdot$\enspace \mbox{Oracle:108~solvesCDH}\allowbreak\enspace$\cdot$\enspace \mbox{PresentationAudit:34~ofCyclic}\par}\smallskip

\begin{theorem}[Four field elements]\label{thm:main}
Using RH for the forward direction, there exist a deterministic program
$R$, a polynomial $T$ and a constant $C$ such that for every prime $p$
one can choose $a_3,a_2,a_1,a_0\in\F$ with the following property.
Let $\sigma_p$ be their four padded $\ell$-bit words in that order.
For every $G=\langle g\rangle$ of order $p$ and every $a\in\F$,
\[
 R^{\CDH_g}(p,g,[a],\sigma_p)=a
 \quad\text{within } T(\ell)\text{ transitions and } C\ell^4\text{ queries}.
\]
Conversely, CDH reduces to discrete logarithm unconditionally with
one query, no advice and at most $9\ell+8$ transitions.
\end{theorem}

\noindent
The standalone proposition \texttt{CDHDLog.Theorem1} is
$(\mathrm{RH}\Rightarrow\mathrm{Forward})\land\mathrm{Reverse}$.
Here \texttt{Forward} allows any string of length at most $4\ell$.
The stronger \texttt{four\_on\_cyclic} supplies exactly four words and
quantifies over the group and generator after choosing them. The only analytic use of RH is the contour shift in Section~3. The
verification note explains how an external proof supplies that input.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Oracle:128~Theorem1}\allowbreak\enspace$\cdot$\enspace \mbox{FourElements:14~FourElements}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:23~advised\_all\_primes}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:36~four\_on\_cyclic}\par}\smallskip

\paragraph{Order-dependent advice.}
Writing $P$ for a presentation, the order of quantifiers is
\[
  \exists R,T,C\quad \forall p\text{ prime}\quad \exists\sigma_p\quad
  \forall P\quad\forall a\in\F.
\]
Thus two presentations of the same order share their advice even when
their generators differ. A change of prime can change the advice while
leaving the program and both bounds unchanged. Section~6 explains when
these choices fit into one circuit at each security parameter.

\paragraph{Reverse direction.}
From the stack $[a],[b],g$ query the first label. Reverse the returned
bit list and initialize the accumulator to the identity. Reading a bit
$d$ updates $[b]^n$ to $[b]^{2n+d}$ by squaring and possibly multiplying
by $[b]$. The final value is $[ab]$. The program uses at most two
transitions per bit to reverse the list and seven per bit for powering,
plus eight fixed transitions. The forward proof occupies Sections~3--5.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Reverse:13~reverseCode}\allowbreak\enspace$\cdot$\enspace \mbox{Reverse:119~solves\_reverse}\allowbreak\enspace$\cdot$\enspace \mbox{Reverse:144~reverse}\par}\smallskip

\newpage
\section{Squarefree orders in a short interval}\label{sec:count}

For $b>0$, call $m\in\mathbb N$ \emph{eligible} at $X$ if it is odd,
squarefree, and satisfies
\[
 m\in I(X)=[X-X^{3/4}/2,X+X^{3/4}/2],\qquad
 b(\log X)^4\le q\le(\tfrac12\log X)^4\quad(q\text{ prime},\ q\mid m).
\]
Write $\mathcal A(b)$ if some $c>0$ gives at least
$\sqrt X\exp(c\log X/\log\log X)$ distinct eligible integers for
every sufficiently large real $X$.

\begin{proposition}\label{prop:count}
RH gives $\mathcal A(b)$ for $b=\exp(-12)$, with $c=1/32$.
\end{proposition}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Analytics:17~eligible}\allowbreak\enspace$\cdot$\enspace \mbox{Analytics:28~Proposition2}\allowbreak\enspace$\cdot$\enspace \mbox{Mass:54~abundance\_of\_retained}\allowbreak\enspace$\cdot$\enspace \mbox{Abundance:90~proposition2}\par}\smallskip

Set $L=\log X$ and
\[
 k=\left\lceil\frac{L}{4\log(L/2)-4}\right\rceil,\qquad
 Y=\exp(L/k),\qquad \Delta=X^{-1/4}/4.
\]
Rounding changes $\log Y$ by $O((\log L)^2/L)$, so
$4\log L-8\le\log Y\le4\log(L/2)-4$ eventually. Thus
$k\sim L/(4\log L)$, $Y^k=X$ and primes in $(\e^{-4}Y,\e^4Y)$ already
satisfy the factor bounds.

Normalize an even smooth bump equal to one on $[-3,3]$, between zero
and one elsewhere and supported in $[-7/2,7/2]$. The resulting density
$w$ has supremum at most $1/6$. With $q$ running over primes, put
\[
 u_q=\log(q/Y),\quad Z=\sum_q\frac{\log q}{q}w(u_q),\quad
 a_q=\frac{\log q}{qZ}w(u_q),\quad
 \phi(t)=\sum_q a_q\e^{itu_q},\quad
 \psi(t)=\int_{\R}w(v)\e^{itv}\,dv.
\]

\begin{lemma}[Fixed strip]\label{lem:prime}
Using RH, for all large $L$, $Z\ge99/100$ and uniformly for $|t|\le X$,
\[
 |\phi(t)-\psi(t)|\ll Y^{-31/64}\bigl(\log(2+|t|)+(\log Y)^2\bigr).
\]
\end{lemma}

\begin{proof}
Include prime powers with von Mangoldt weights. The test function
and its Mellin transform are
\[
 h_t(x)=x^{-1}w(\log(x/Y))\e^{it\log(x/Y)},\qquad
 H_t(s)=Y^{s-1}\int w(v)\e^{(s-1+it)v}\,dv .
\]
Integrate $H_t$ against
$-\zeta'/\zeta$ on $\Re s=2$. Removing the pole at $1$ gives the main
term $H_t(1)=\psi(t)$ by Mellin inversion, since the support lies above
$1$. RH permits moving the remaining integral to $\Re s=33/64$.
On this strip the logarithmic derivative with pole removed is
$O(\log(2+|\Im s|))$ by the local partial fraction estimate and the
unit-interval zero count~\cite[Chapter~IX]{titch}. Repeated integration
by parts bounds $H_t$ by $O(Y^{\Re s-1}(1+|\Im s+t|)^{-3})$.
Thus the horizontal integrals vanish and the new line contributes
$O(Y^{-31/64}\log(2+|t|))$. At most $O(\sqrt Y\log Y)$ higher powers
contribute $O(\log Y/Y)$ each. Taking $t=0$ gives $Z=1+o(1)$.
Dividing by $Z$ and using $|\psi|\le1$ proves the estimate.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{SinglePrime:54~Shape}\allowbreak\enspace$\cdot$\enspace \mbox{Abundance:65~fixed\_strip}\allowbreak\enspace$\cdot$\enspace \mbox{SinglePrime:127~proposition2\_of\_strip}\par}\smallskip

\noindent
The original \texttt{Analytics.lean} declaration \texttt{Lemma3} asks
for exponent $1/2$, every admissible density and all real frequencies.
It is a statement only. In particular, proving Proposition~2 does
not certify that version of Lemma~3. The declaration
\texttt{Strip.fixed\_strip} proves exactly the estimate needed here
for the fixed bump. Its exponent gives $Y^{-31/64}\asymp L^{-31/16}$.
Even at the top frequency, multiplication by $\log(2+X)$ leaves
$O(L^{-15/16})$, enough for the high-frequency argument below.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Analytics:54~Lemma3}\allowbreak\enspace$\cdot$\enspace \mbox{Density:12~density}\allowbreak\enspace$\cdot$\enspace \mbox{SinglePrime:104~FixedStrip}\allowbreak\enspace$\cdot$\enspace \mbox{SinglePrime:107~prime\_of\_strip}\par}\smallskip

\newpage
\subsection{Distinct products and a diagonal moment}

\begin{proof}[Proof of Proposition~\ref{prop:count}]
Draw $k$ primes independently with masses $a_q$, discarding tuples
with repeated primes without renormalizing. For a $k$-element set $S$ of primes, write
$m_S=\prod_{q\in S}q$, $v_S=\log(m_S/X)$ and $b_S=k!\prod_{q\in S}a_q$.
Put $F(t)=\sum_S b_S\e^{itv_S}$ and $A=\max a_q\ll(\log Y)/Y$. In particular $A\le L^{-63/16}$ eventually.

Take an even smooth probability density $W\le1$ supported in $(-1,1)$.
Set $P=W*W$, $\kappa(u)=|\int W(v)\e^{-2\pi iuv}\,dv|^2$ and
$\nu(u)=4\pi u/\Delta$. Since $0\le P\le1$ and $P$ vanishes outside
$(-2,2)$, inversion gives
\[
 \int_{\R} F(\nu(u))\kappa(u)\,du
 =\sum_S b_S P(2v_S/\Delta)\le\sum_{|v_S|\le\Delta}b_S .
\]
For $r=\lfloor k/8\rfloor$ the same argument gives the diagonal bound
\[
 \int_{\R}|\phi(\nu(u))|^{2r}\kappa(u)\,du\le r!A^r .
\]
Indeed each product of $r$ primes is at most $(\e^4Y)^r=X^{1/8+o(1)}$.
Unequal integer products have logarithms separated by more than
$\Delta$, so their terms vanish. For any first tuple at most $r!$
second tuples have the same product and each weighs at most $A^r$.

\paragraph{Low frequencies.}
For $|t|\le L$, collisions and Lemma~3 give
$|F(t)-\psi(t)^k|\ll k^2A+kL^{-31/16}\log^2 L=O(L^{-3/4})$.
On $|t|\le1/(4\sqrt k)$, evenness and $\cos x\ge1-x^2/2$ give
$\psi(t)\ge1-8t^2\ge1-1/(2k)$. Hence the real part of $F$ is bounded
below by a positive constant there. On a fixed compact interval
the negative part of $\psi^k$ is exponentially small, since
$|\psi(t)|<1$ off zero. Beyond a large fixed constant up to $L$,
$|\phi|\le1/2$ by decay, so $|F|\le2^{-k}+k^2A$.
Using $\kappa(0)=1$ and $du=\Delta\,dt/(4\pi)$ gives a contribution
$\gg\Delta/\sqrt k$ after errors of order $O(\Delta L^{-3/4})$.

\paragraph{High frequencies.}
For $L\le |t|\le X$, Lemma~3 gives $|\phi|\le L^{-7/8}/2$ eventually.
The distinct-product recurrence gives $|F|\le(|\phi|+kA+\sqrt{kA})^k$.
Indeed, for ordered distinct products of length $j$ in any subset of
the support, expand in the first index. Replacing the sum on the
remaining indices by the unrestricted distinct sum on that subset
has error at most $(j-1)A$ times the maximum shorter sum of length
$j-2$ with one index removed. After at most $k$ deletions the linear
sum differs from $\phi$ by at most $kA$. Induction now gives the bound,
since $D=|\phi|+kA+\sqrt{kA}$ satisfies $D^2\ge(|\phi|+kA)D+kA$.

Here $D\le L^{-7/8}$ and $4(kA+\sqrt{kA})^2\le L^{-23/8}$
eventually. Separating $2r$ factors gives
\[
 |F(t)|\le L^{-7(k-2r)/8}
 \left((2|\phi(t)|)^{2r}+L^{-23r/8}\right).
\]
The estimate $4^r r!A^r\le(4kA)^r\le L^{-23r/8}$ together with the diagonal bound and
$\int\kappa=P(0)\le1$ gives a total $O(L^{-7(k-2r)/8-23r/8})=
X^{-65/256+o(1)}=o(\Delta/\sqrt k)$. For $|\nu(u)|>X$ the contribution
is $O(1/(X\Delta))$ since $\int |u|\kappa(u)\,du<\infty$.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Kernel:64~P}\allowbreak\enspace$\cdot$\enspace \mbox{Moment:68~moment}\allowbreak\enspace$\cdot$\enspace \mbox{Frequencies:119~decay}\allowbreak\enspace$\cdot$\enspace \mbox{High:31~high}\allowbreak\enspace$\cdot$\enspace \mbox{Integrated:82~retained}\par}\smallskip

\paragraph{Counting the products.}
The retained mass is therefore $\gg\Delta/\sqrt k$.
Each contributing set gives $m_S=X\e^{v_S}\in I(X)$ by
$|\e^v-1|\le2|v|$ for $|v|\le\Delta$. Stirling's bound yields
\[
 b_S\le\frac{k!}{m_S}\left(\frac{\log Y+4}{6Z}\right)^k
 \le 2\exp(-3L/4-k/4).
\]
Indeed $Y^{1/4}\sim L/(2\e)$ and after factoring out $X^{-3/4}$
the base of the remaining power is at most $1/(3Z)+o(1)<\e^{-1/4}$.
Distinct sets have distinct products. Dividing by the maximum mass gives
$\gg\sqrt X\,\e^{k/4}/\sqrt k$, sufficient for $c=1/32$.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{MassAtoms:76~atom\_bound}\allowbreak\enspace$\cdot$\enspace \mbox{Mass:36~many}\par}\smallskip

\newpage
\section{Choosing the curve and its coordinates}\label{sec:curve}

For squarefree $f$ of degree five over $\F$ in odd characteristic,
let $J_f$ be the group on reduced pairs $(U,V)$ with $U$ monic,
$\deg V<\deg U\le2$ and $U\mid f-V^2$, where $\deg 0=-\infty$.
The identity is $(1,0)$ and negation changes $V$ to $-V$.
An affine point $P=(x,y)$ with $y^2=f(x)$ gives $D_P=(X-x,y)$.
The formal construction uses the ideal $(U,y-V)$ in the affine
coordinate ring. Its product with its conjugate is $(U)$.
Cantor composition~\cite{cantor} computes the ideal-class product.
Reduction preserves that class and gives a unique reduced pair.
The degree bound behind uniqueness is that a nonzero $y$ term in
$A+By$ forces $\deg(A^2-fB^2)\ge5$, whereas two reduced inputs have
total degree at most four. The ideal proof supplies the group law
on the pairs themselves.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Curves:22~Reduced}\allowbreak\enspace$\cdot$\enspace \mbox{Curves:47~Jacobian}\allowbreak\enspace$\cdot$\enspace \mbox{IdealUnique:35~unique}\allowbreak\enspace$\cdot$\enspace \mbox{IdealComposition:35~cantor\_iff}\allowbreak\enspace$\cdot$\enspace \mbox{QuinticLaw:62~jacobian}\par}\smallskip

\begin{corollary}\label{cor:curve}
Fix $b>0$ with $\mathcal A(b)$. Every sufficiently large prime $p$
admits a squarefree $f_0=X^5+b_3X^3+b_2X^2+b_1X+b_0$ with no rational
root, such that $J_{f_0}$ is cyclic of eligible order $N$ at $p^2$.
\end{corollary}

\begin{proof}
For each $\epsilon>0$, the formal statement \texttt{Spectrum.Sparse}
bounds the number of missing eligible orders, for large $p$ and $X=p^2$,
strictly below $p\exp(\epsilon\log X/\log\log X)$. Taking $\epsilon=c$
leaves a represented order. An abelian group of squarefree order is
cyclic by its prime decomposition. A root $x$ would give a nonidentity
class $(X-x,0)$ of order two, impossible for odd $N$. The prime factors
of $N$ lie between $16b(\log p)^4$ and $(\log p)^4$.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{QuinticExceptions:12~Sparse}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaSpectrum:38~sparse}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:11~corollary4}\par}\smallskip

\paragraph{Two ways to justify the count.}
For a short proof on paper, Lenstra, Pila and Pomerance~\cite[Theorem~1.1]{lpp}
give at most $p$ exceptions in $I(p^2)$ for $p>8100$. A quintic $F$ of
leading coefficient $d$ becomes monic by replacing it with $d^{-6}F(dX)$.
Translation removes the quartic term. Both operations preserve the order.
The Lean proof establishes the required bound directly for eligible
orders. The following argument identifies the intermediate results it uses.

\subsection{Realization in the formal proof}

For $p>8100$ the arithmetic part attaches to each odd $m\in I(p^2)$ outside a set
of size at most $p$ a regular quartic
\[
 Q(T)=(T^2+p)^2-aT(T^2+p)+dT^2,\qquad Q(1)=m .
\]
Here $a,d$ are odd, $p\nmid d$, $2|a|\sqrt p-4p\le d\le a^2/4\le4p$,
and $a^2-4d$ and $(d+4p)^2-4pa^2$ are nonsquares in $\mathbb Z$.
Eligibility also implies $p\nmid m$ eventually since $(\log p)^4<p$.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{WeilQuartic:23~regular}\allowbreak\enspace$\cdot$\enspace \mbox{WeilExceptions:57~odd\_orders}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaSpectrum:21~prime\_to\_char}\par}\smallskip

The geometric part constructs a complex torus with endomorphism $\pi$.
The determinant of $1-\pi$ gives $|\ker(\pi-1)|=Q(1)$.
A valuation distinguishes the roots in each conjugate pair. The normalized
theta construction produces a degree-five squarefree model over $\F$
and an endomorphism $F$ acting by Frobenius on the reduced data.
For odd $m$ prime to $p$, the comparison map injects the source kernel
into $H=\ker(F-1)$, so $m\mid |H|$. These are the substantial geometric
steps. The indicated modules contain their proofs.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{ThetaComparison:20~source\_order}\allowbreak\enspace$\cdot$\enspace \mbox{WittOrientation:58~oriented}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaPrimeModel:28~model}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaComparison:68~order\_dvd}\par}\smallskip

With $N_i$ counting points over $\mathbb F_{p^i}$ including infinity,
the two independent counts give
\[
 2|J_f|+2p=N_1^2+N_2=2|H|+2p.
\]
For the first equality, rational unordered pairs with repetition number
$N_1(N_1+1)/2+(N_2-N_1)/2$. The $p+1$ fibers of the hyperelliptic map
collapse to one class. The second count uses Frobenius on the theta
model. Since $5|H|<9p^2<10m$, the positive multiple $|H|$ equals $m$.
Normalization now places $m$ among the orders in Corollary~4.
This proves the needed exception bound without a lower bound on
the number of curves attaining each order.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{PointIdentity:70~point\_identity}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaEnumeration:37~fixed\_reduced}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaRealize:46~realize}\allowbreak\enspace$\cdot$\enspace \mbox{ThetaSpectrum:29~mem\_regular}\par}\smallskip

\newpage
\subsection{Generators and multipliers}

\begin{lemma}\label{lem:generator}
Uniformly over the models of Corollary~4 for fixed $b$, all but $o(p)$
affine rational points give generators.
\end{lemma}
\begin{proof}
For $q\mid N$ prime let $m_q$ be the number of points mapping into
the subgroup of index $q$. Of their $m_q^2$ ordered pairs at most
$m_q$ are conjugate pairs. Each remaining pair gives a reduced divisor
of degree two, which determines both points up to permutation.
Thus $m_q(m_q-1)\le2N/q$. Every nongenerator belongs to such a
subgroup. Summing $1+\sqrt{2N/q}$ over $O(\log p)$ primes of size
$\gg(\log p)^4$ gives $O(p/\log p)$.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Generators:36~point\_pair\_bound}\allowbreak\enspace$\cdot$\enspace \mbox{Cover:86~lemma5}\par}\smallskip

\begin{lemma}\label{lem:ratio}
For $U\subseteq\F^\times$ and $M\ge2$ at most
$M^2+|U|^2/(M-1)$ ratios $h$ support $z,zh,\ldots,zh^{M-1}$ in $U$.
\end{lemma}
\begin{proof}
At most $\sum_{j<M}j<M^2$ ratios have positive order below $M$.
Each remaining progression gives $M-1$ distinct consecutive ordered
pairs, and each such pair determines its ratio.
\end{proof}

\begin{proposition}[Choice of coordinates]\label{prop:scale}
Under the hypotheses of Corollary~4 we can choose $f$ as there so that,
writing $h=f(0)$ and $M=1000\ell^2$, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f(1)$ is a nonzero square and either point above $1$ gives a generator.
\item Some $h+j$ with $0\le j<\ell$ is a nonsquare.
\item For every $a\ne0$, some $f(c_j h^i a)$ is square with $1\le j\le\ell$
and $0\le i<M$. The $c_j$ are the successive least positive residues
making the polynomials $f(c_jX)$ pairwise coprime.
\end{enumerate}
\end{proposition}

\begin{proof}
For the initial model $f_0$, each earlier multiplier excludes at most
$25$ choices, since a common root fixes the ratio of two nonzero roots.
Thus all greedy choices lie in $1,\ldots,25\ell$ for $p>25\ell$.
Write $\chi$ for the quadratic character with $\chi(0)=0$ and let $U$
be the set of nonzero $z$ with $\chi(f_0(c_jz))=-1$ for every $j$.

The character estimate used in Lean is
\[
 \left|\sum_{x\in\F}\chi(F(x))\right|\le(2d+6)\sqrt p
 \quad\text{for squarefree }F,\quad d=\deg F\ge1,\quad
 \max(8,4d)\le\lfloor\sqrt p\rfloor.
\]
This follows immediately from Weil's bound~\cite[Theorem~5.41]{ln}.
The development proves the displayed estimate by Stepanov's method,
using linear dependence to construct an auxiliary polynomial and counting
zeros with multiplicity. For $s=\lceil\ell/2\rceil$, expand the product
on the right below. Each nonempty subset $S$ gives a squarefree
polynomial of degree $5|S|$, so
\[
 |U|\le 2^{-s}\sum_{z\in\F}\prod_{j=1}^s(1-\chi(f_0(c_jz)))
 \le p2^{-s}+(5s+6)\sqrt p\le3\ell\sqrt p
\]
eventually. Here $\sum_S|S|=s2^{s-1}$. With the plus sign and the
linear factors $h+j$, the same argument bounds failures of (ii) by
$s+p2^{-s}+(s+6)\sqrt p=o(p)$, allowing separately for zeros.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Stepanov:106~bound}\allowbreak\enspace$\cdot$\enspace \mbox{Elementary:105~half\_misses}\allowbreak\enspace$\cdot$\enspace \mbox{Elementary:172~character\_estimates}\allowbreak\enspace$\cdot$\enspace \mbox{Ratio:13~ratio\_bound}\par}\smallskip

Vary $u\in\F^\times$ and put $f_u(X)=u^{-10}f_0(u^2X)$,
$h_u=b_0u^{-10}$. The isomorphism $(x,y)\mapsto(u^2x,u^5y)$ preserves
the group law. The greedy list is unchanged, and the set of misses
becomes $u^{-2}U$. Each $h_u$ occurs at most ten times since $b_0\ne0$.
The polynomial $f_0(X^2)$ is squarefree of degree ten. The character
estimate gives $p/2+O(\sqrt p)$ scalings with a point above $1$.
Lemma~5 removes only $o(p)$ of these, since each original point has at
most two choices of $u$ and the two signs give opposite classes.
Condition (ii) costs a further $o(p)$ choices.

Failure of (iii) implies that $U$ contains a length-$M$ progression
starting at $u^2a$ with ratio $h_u$. Lemma~6 rules out at most
$10(M^2+9\ell^2p/(M-1))\le o(p)+(90/999)p$ scalings. A positive
number remain, proving all three conditions together.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Scaling:35~scale\_transport}\allowbreak\enspace$\cdot$\enspace \mbox{Recovery:100~proposition7\_of\_inputs}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:14~proposition7}\par}\smallskip

\newpage
\section{The deterministic oracle algorithm}\label{sec:alg}

\begin{proof}[Forward direction of Theorem~\ref{thm:main}]
By Propositions~2 and~7, for every sufficiently large prime we may fix
$f=X^5+a_3X^3+a_2X^2+a_1X+a_0$ with properties (i)--(iii).
Encode the four coefficients in descending order of degree, padding each
little-endian expansion on the right with zeros to length $\ell$.
The program receives neither the order $N$ of the auxiliary group nor
its factorization. It returns zero immediately when $[a]$ is the identity.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Advice:15~fieldWord}\allowbreak\enspace$\cdot$\enspace \mbox{Advice:42~advice}\allowbreak\enspace$\cdot$\enspace \mbox{Advice:54~parse\_advice}\allowbreak\enspace$\cdot$\enspace \mbox{RunAll:49~runAll\_ok}\par}\smallskip

\paragraph{Public data.}
Set $h=a_0$. Find a nonsquare $\xi=h+j$ using (ii) and a square root
$y$ of $f(1)$. By (i), $B=(X-1,y)$ generates $J_f$.
Form the product $S$ of the primes at most $\ell^4$.
Since $N\mid S$ and $S$ is squarefree, for every prime $q\mid S$,
\[
 q\mid N\quad\Longleftrightarrow\quad (S/q)B\ne0 .
\]
Indeed the right side says $N\nmid S/q$. This recovers exactly the
prime factors of $N$. The product has $O(\ell^4\log(2\ell))$ bits,
so trial division, multiplication and these scalar tests take
polynomial time. The computation so far uses no CDH calls.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Projection:21~discover\_correct}\allowbreak\enspace$\cdot$\enspace \mbox{OrderMachine:92~findOrder}\allowbreak\enspace$\cdot$\enspace \mbox{RunPublic:19~runPublic\_ok}\par}\smallskip

\paragraph{Implicit arithmetic.}
An explicit residue $z$ is known in binary. An implicit residue is
available as $[z]$. The group law and inversion implement addition
and negation. One oracle call implements multiplication. We can encode
constants by powering $g$, compare labels, and invert nonzero residues
by powering to $p-2$ with $O(\ell)$ calls. Cantor composition and
reduction have bounded degrees, so the Euclidean divisions take a bounded
number of field operations and zero tests. An addition of implicit
reduced pairs therefore takes $O(\ell)$ calls.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Implicit:12~cdh}\allowbreak\enspace$\cdot$\enspace \mbox{Implicit:32~power}\allowbreak\enspace$\cdot$\enspace \mbox{Implicit:51~inversion}\allowbreak\enspace$\cdot$\enspace \mbox{Curves:39~Cantor}\par}\smallskip

\paragraph{Roots.}
Treat zero separately and test nonzero squares by Euler's criterion.
For a nonzero square $v$, write $(p-1)/2=2^s m$ with $m$ odd. Initialize
$u=\xi^m$, $w=v^m$ and $R=v^{(m+1)/2}$. The invariant is
\[
 u^{2^s}=-1,\qquad w^{2^s}=1,\qquad R^2=vw .
\]
For $s>0$ the test $w^{2^{s-1}}$ gives $1$ or $-1$. In the second
case replace $(R,w)$ by $(Ru,wu^2)$, so the new $w$ has
$2^{s-1}$-st power one. In either case square $u$ and decrease $s$
by one. This preserves the invariant and ends with $R^2=v$.
The label routine charges at most $\ell^2+10\ell$ calls. The compiled
machine uses a looser cubic bound for this part. Both fit within the
quartic bound of Theorem~1.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Roots:31~correct\_spec}\allowbreak\enspace$\cdot$\enspace \mbox{Roots:66~sqrtLabel}\allowbreak\enspace$\cdot$\enspace \mbox{Roots:75~sqrt\_spec}\allowbreak\enspace$\cdot$\enspace \mbox{RootMachine:34~query\_bound}\par}\smallskip

\paragraph{Embedding.}
Test $f(ra)$ implicitly for the list
$r=jh^i$ with $1\le j\le25\ell$ and $0\le i<1000\ell^2$.
The greedy multipliers of (iii) occur in this list. They certify
coverage without requiring any online gcd computation to select them.
For large $p$ all trials are nonzero. A reverse scan retaining each
success picks the first match in forward order. With its explicit $r$,
form the implicit pair $D=(X-ra,v)$ where $v^2=f(ra)$.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Candidates:33~candidate\_coverage}\allowbreak\enspace$\cdot$\enspace \mbox{TrialSearch:51~trialSearch\_success}\allowbreak\enspace$\cdot$\enspace \mbox{RunNonzero:22~runNonzero\_ok}\par}\smallskip

\newpage
\paragraph{Decoding.}
Write $D=dB$ with $0\le d<N$. For each prime $q\mid N$ the point
$B_q=(N/q)B$ has order $q$. Exactly one of the explicit $jB_q$,
$0\le j<q$, agrees with the implicit $(N/q)D$. Thus we learn $d\bmod q$.
The Chinese remainder theorem recovers $d$ because $N$ is squarefree,
as in Pohlig--Hellman~\cite{ph}. After each scan, the machine retains
the canonical residue of $d$ modulo the product of the primes processed
so far. The last product is $N$. Compute $dB$ explicitly. Uniqueness
of the reduced pair gives $U=X-ra$, so the answer is $-U(0)/r$.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Projection:159~restore\_correct}\allowbreak\enspace$\cdot$\enspace \mbox{ResidueMachine:98~crt\_recovery}\allowbreak\enspace$\cdot$\enspace \mbox{Decode:27~decode\_ok}\par}\smallskip

\paragraph{Costs and the finite prefix.}
At most $25000\ell^3$ trials take at most $2\ell+5$ calls each.
There are $O(\ell)$ prime divisors and $\log N=O(\ell)$, so the
projections take $O(\ell^2)$ implicit additions and $O(\ell^3)$
calls. Encoding the $O(\ell^5)$ explicit comparison candidates only
uses ordinary group operations. The formal query budget separates the trial,
root and projection terms. In the notation of \texttt{RunPublic} it is
\[
 175000\ell^4 + (5+\mathrm{RootCode.calls}(p)) +
 (2\ell+1)\,\mathrm{residueCalls}(p) \le C\ell^4.
\]
Here $175000$ bounds the trial coefficient alone. The compiled program
has a polynomial transition bound covering all bit arithmetic, loops and output, and a
separate $C\ell^4$ bound on the query counter.

Choose one cutoff covering every exceptional prime, including $2$.
For primes in that finite prefix the same program uses enumeration and
four zero words. The prefix has a constant maximum cost, absorbed in
the clock. This proves the claimed order of quantifiers.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Candidates:24~candidate\_budget}\allowbreak\enspace$\cdot$\enspace \mbox{RunPublic:33~queryFactor\_bound}\allowbreak\enspace$\cdot$\enspace \mbox{FourElements:73~all\_orders}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:31~four\_elements}\par}\smallskip

\section{Non-uniform consequences}\label{sec:adv}

A level at parameter $\lambda$ has finitely many descriptions. The
padded order, generator encoding and public tag together identify each
description. Each of the three strings has width $w$, with $p<2^w$. Several strings
may encode the same element. Each valid string represents a unique
element for the given description. Residue outputs use padded
little-endian bits. One circuit is fixed before sampling. Its NAND
and oracle gates read earlier wires. A NAND gate costs three units.
An oracle gate with $i$ input and $o$ output wires costs $1+i+o$.
The cost also includes the final output wires.

An \emph{efficient} family has polynomially bounded widths and numbers
of distinct orders per level, with ordinary polynomial-size circuits
for multiplication, inversion and equality. The number of descriptions
may be exponential. Exact oracles need only be correct on valid encodings.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Circuits:28~Net}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:35~Net.cost}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:54~Level}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:73~Level.desc}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:82~Efficient}\par}\smallskip

\begin{corollary}[Exact oracles]\label{cor:table}
Given \texttt{Forward}, on every efficient family there are deterministic
polynomial-size oracle circuit reductions in both directions.
\end{corollary}
\begin{proof}
Hardwire one advice word per order and select by the public order.
Unroll the polynomial clock, making halted configurations absorbing.
Each transition adds at most a polynomial number of cells. Separate
presence and value bits distinguish an empty cell from a stored zero.
The group circuits and oracle gates simulate each active instruction,
so induction on time gives the required output. The reverse circuit
uses one logarithm gate and ordinary powering. The bound on executed
queries in Theorem~1 need not count all gates in this unrolling.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Circuits:109~Corollary8}\allowbreak\enspace$\cdot$\enspace \mbox{WireCompile:53~compile\_one}\allowbreak\enspace$\cdot$\enspace \mbox{WireFamily:68~corollary8}\allowbreak\enspace$\cdot$\enspace \mbox{WireSingle:77~one\_query}\par}\smallskip

\newpage
\subsection{Online amplification}

Fix one description. A stateless solver $A$ uses fresh uniform coins
from a finite nonempty set on each call. Interpret an invalid output
of the prescribed width as the identity. For a prescribed pair
$X=g^u,Y=g^v$, draw independent uniform $r\in\F^\times$ and $c,d\in\F$.
The vote in the formalization is
\[
 Z=A(X^rg^c,Yg^d),\qquad W=(ZX^{-rd}Y^{-c}g^{-cd})^{r^{-1}} .
\]
This form of self-reduction is related to the oracle analysis
of Maurer and Wolf~\cite{mw}. Take a plurality with a fixed tie rule.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Nonuniform:204~Solver}\allowbreak\enspace$\cdot$\enspace \mbox{Nonuniform:211~candidate}\allowbreak\enspace$\cdot$\enspace \mbox{Nonuniform:361~plurality}\allowbreak\enspace$\cdot$\enspace \mbox{Amplification:32~vote}\par}\smallskip

\begin{lemma}[Online amplification]\label{lem:amplify}
For uniform-pair success at least $\delta>0$ and $0<\eta<1$, the
answer on any prescribed pair has error at most $\eta$. The count of
solver calls, bits for the external draws and comparisons, or the cost
of small-order enumeration, is polynomial in $\ell$, $1/\delta$ and
$\log(1/\eta)$.
\end{lemma}
\begin{proof}
If $p-1<2/\delta$, enumerate the exponents. Otherwise $U=ru+c$ and
$V=v+d$ are independent uniform residues jointly independent of $r$.
Write $Z=g^{UV+E}$. Then $W=g^{uv+E/r}$. Conditional on $U,V$ and
the solver coins, $E$ is fixed. For $E\ne0$ the error is uniform among
the $p-1$ wrong answers. The correct answer has mass at least $\delta$
and each rival has mass at most $\min(\delta/2,1-\delta)$.

For one rival assign weight $3/4$ to a correct vote, $4/3$ to a vote
for that rival and $1$ otherwise. The mean is at most
\[
 1-\delta/4+\min(\delta/2,1-\delta)/3\le1-\delta^2/8,
\]
by splitting at $\delta=2/3$. A tie or loss makes the product of the
weights at least one. Independence bounds its expectation by
$\exp(-t\delta^2/8)$. With $t=\lceil8\delta^{-2}\log(2p/\eta)\rceil$
the union bound over rivals gives error at most $\eta/2$.

For each of the $3t$ draws from $n$ possibilities use
$\lceil\log_2 n\rceil$ bits per attempt and reject values at least $n$.
After $j=\lceil\log_2(6t/\eta)\rceil$ attempts the chance of exhaustion
is at most $2^{-j}$. On success the draws are uniform. Exhaustions add
at most $\eta/2$ in total. The formal work bound is $p$ in the small
case and $t+3tj\ell+t^2$ otherwise. Both satisfy the stated bound.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Concentration:98~ideal\_trials}\allowbreak\enspace$\cdot$\enspace \mbox{FiniteTrials:125~accuracy}\allowbreak\enspace$\cdot$\enspace \mbox{Amplification:64~work}\allowbreak\enspace$\cdot$\enspace \mbox{Budget:80~lemma9}\par}\smallskip

\paragraph{What the cost covers.}
The online count excludes the solver's internal randomness and work.
It gives no complete bit-time bound for validation, group arithmetic
and scheduling. The circuit theorem below uses a separate simultaneous
choice of votes and has its own size proof.

\subsection{Success across descriptions}

A \emph{canonical} family is efficient, has one encoding per element
and admits polynomial-size validation circuits. Fix any sequence of
laws on descriptions. Conditional on the description, exponents are
independent and uniform. Success requires the exact output encoding.
A problem is \emph{broken} if one ordinary polynomial-size circuit
family has average success at least $1/P(\lambda)$ at infinitely many levels,
for some $P\in\mathbb N[X]$ positive at every level.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Circuits:112~Canonical}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:117~Law}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:128~cdhSuccess}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:136~logSuccess}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:140~often}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:144~breaks}\par}\smallskip

\newpage
\begin{theorem}[Average-case equivalence]\label{thm:adv}
Given \texttt{Forward}, on every canonical family and for every sequence
of laws, CDH is broken if and only if discrete logarithm is broken.
Moreover, fix one description per level, a polynomial-size ordinary CDH
family and any positive polynomially bounded integer function $k$.
There exists one polynomial-size ordinary logarithm family correct on
every input at every level where the CDH success for that description
is at least $1/k(\lambda)$.
\end{theorem}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Circuits:149~fixedGroup}\allowbreak\enspace$\cdot$\enspace \mbox{Circuits:157~Theorem10}\allowbreak\enspace$\cdot$\enspace \mbox{Consequences:14~theorem10}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:57~nonuniform}\par}\smallskip

\begin{proof}
Group descriptions by prime order. For $p\le2k$ use enumeration.
Otherwise a test consists of a description with success at least $1/k$,
a prescribed pair and one rival. Width bounds give at most $2^b$ tests
per order for polynomially bounded $b$. Validation lets us replace
malformed answers internally by the identity without losing successes.
Use the weights from Lemma~9. A uniform seed has mean factor at most
$1-1/(4k)+1/(6k)=1-1/(12k)$ for every test.

Start each test with potential one. At each round choose a common seed
making the sum of updated potentials at most its average. After
$12k(b+1)$ rounds the sum is at most $2^b\exp(-(b+1))<1$. Every
rival therefore loses on every qualifying test. Hardwire the lists
and select by order. Their sizes and the costs of computing and
comparing votes are polynomial. Substituting these circuits for the
oracle in Corollary~8 gives exact answers on qualifying descriptions,
including for adaptive queries. This proves the fixed-description claim.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{Nonuniform:434~common\_tape}\allowbreak\enspace$\cdot$\enspace \mbox{Instantiate:47~test\_bound}\allowbreak\enspace$\cdot$\enspace \mbox{GroupFamily:36~forward\_net}\allowbreak\enspace$\cdot$\enspace \mbox{WireAverage:78~fixed\_group}\par}\smallskip

If average CDH success is at least $1/P$, put $k=2P$. Descriptions
below threshold contribute at most $1/(2P)$, so qualifying descriptions
have mass at least $1/(2P)$. The logarithm family succeeds on all of
them. Conversely, use the logarithm circuit on the first input and
raise the second to its answer. Conditional success dominates logarithm
success. Averaging proves the converse.
\end{proof}
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{GroupFamily:46~reverse\_net}\allowbreak\enspace$\cdot$\enspace \mbox{WireAverage:42~good\_average}\allowbreak\enspace$\cdot$\enspace \mbox{WireAverage:83~theorem10\_of\_nets}\par}\smallskip

\section{Scope and verification}\label{sec:scope}

\paragraph{Offline choice.}
The advice depends on $p$. One word for all primes of a given bit
length would require different quantifiers. The selector in
\texttt{FourSearch} tests a list of $p^4$ tuples. It checks every
exponent in the exponent presentation for the required output, clock
and query bound. Transport to arbitrary labels makes selection equivalent
to \texttt{FourElements}. This holds for every prime.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{FourSearch:14~length\_tuples}\allowbreak\enspace$\cdot$\enspace \mbox{AdviceTest:107~verify\_iff}\allowbreak\enspace$\cdot$\enspace \mbox{FourSearch:61~four\_iff}\allowbreak\enspace$\cdot$\enspace \mbox{FourSearch:82~selected\_iff}\par}\smallskip

A separate search, \texttt{synthesize}, tests a list of $2^{4\ell+1}-1$
bit strings of length at most $4\ell$ for the large-prime code. Its
success is eventual under RH. The result \texttt{uniform\_of\_producer}
requires a polynomial-time producer, which this development does not
supply. Offline choices lie outside the online bound.
\par\smallskip{\raggedright\noindent\color{ink}\fontsize{8}{10}\selectfont\sffamily\textbf{Lean}\enspace \mbox{AdviceSearch:23~length\_candidates}\allowbreak\enspace$\cdot$\enspace \mbox{AdvicePrefix:121~synthesize}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:70~synthesis}\allowbreak\enspace$\cdot$\enspace \mbox{FourConclusion:77~uniform\_of\_producer}\par}\smallskip

\paragraph{Proof boundary.}
The standalone project takes Mathlib's RH proposition as input.
The proof of \texttt{CDHDLog.nonuniform} combines four-word advice,
selection, the reverse program and both circuit results. It requires
no separate distribution or geometric realization hypothesis.
The stronger distribution statement occurs only in an alternative
route. The concrete circuit proof likewise bypasses the proposed
abstract \texttt{CircuitModel} interface. The verification note identifies
the external RH application and the checks available in this snapshot.
\clearpage
\section*{Verification note}

\paragraph{Standalone project.}
The references beside each proof give the file stem, line and declaration
under \texttt{lean/Local} or \texttt{lean/Papers}. The snapshot has 430
project modules, Lean 4.35.0 and the Mathlib revision pinned in
\texttt{lake-manifest.json}. The source digest in the README begins
\texttt{5da822322fb57331}. From \texttt{lean/}, run
\texttt{lake exe cache get}, then \texttt{lake build} and
\texttt{lake env lean Local/FourConclusion.lean}. Compare
\texttt{CDHDLog.Theorem1} with its proof \texttt{CDHDLog.theorem1}.
For both main proofs the README lists \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} as the expected axioms. RH occurs in the type,
so an axiom report alone cannot establish that it has been supplied.

\paragraph{External application.}
Appendix B of the 16 December revision (\texttt{main.pdf}) reports
a separate check using the rational specialization of the Dedekind
zeta result~\cite{erh}. In that check \texttt{riemannHypothesis}
supplies the input to \texttt{CDHDLog.four\_elements} and the forward
component of \texttt{CDHDLog.theorem1}. The appendix reports the same
three axioms for the RH theorem, \texttt{cdh\_four} and
\texttt{cdh\_both}. It describes a Lean 4.35.0 run with cached imports
and a compatible port of the external sources. The standalone archive
omits that port and \texttt{rh/Joined.lean}. This revision compares the
texts and sources. It records the earlier check without claiming a fresh
kernel run. The correspondence between prose and Lean remains subject
to review.

\paragraph{Preparation.}
This report was revised with AI assistance using the manuscripts of
14 and 16 December 2026 and the accompanying Lean sources.


\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{2.5pt}
\bibitem{denboer}
B. den Boer.
Diffie--Hellman is as strong as discrete log for certain primes.
\emph{Advances in Cryptology --- CRYPTO '88}, LNCS 403, 530--539, 1990.

\bibitem{cantor}
D. G. Cantor.
\href{https://doi.org/10.1090/S0025-5718-1987-0866101-0}{Computing in the Jacobian of a hyperelliptic curve}.
\emph{Mathematics of Computation} 48(177), 95--101, 1987.

\bibitem{erh}
OpenAI. \emph{The extended Riemann hypothesis for Dedekind zeta functions}.
Preprint and Lean formalization, 11 December 2026 edition, as cited in the 16 December revision.

\bibitem{kms}
N. Koblitz, A. Menezes and I. E. Shparlinski.
\href{https://www.math.uwaterloo.ca/~ajmeneze/publications/dldh.pdf}{Discrete logarithms, Diffie--Hellman, and reductions}.
\emph{Vietnam Journal of Mathematics} 39(3), 267--285, 2011.

\bibitem{lpp}
H. W. Lenstra Jr., J. Pila and C. Pomerance.
\href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/2002b/art.pdf}{A hyperelliptic smoothness test, II}.
\emph{Proceedings of the London Mathematical Society} (3) 84, 105--146, 2002.

\bibitem{ln}
R. Lidl and H. Niederreiter.
\emph{Finite Fields}, 2nd edition.
Encyclopedia of Mathematics and its Applications 20, Cambridge University Press, 1997.

\bibitem{maurer}
U. M. Maurer.
\href{https://crypto.ethz.ch/publications/Maurer94.html}{Towards the equivalence of breaking the Diffie--Hellman protocol and computing discrete logarithms}.
\emph{Advances in Cryptology --- CRYPTO '94}, LNCS 839, 271--281, 1994.

\bibitem{mw}
U. Maurer and S. Wolf.
\href{https://crypto.ethz.ch/publications/files/MauWol96c.pdf}{Diffie--Hellman oracles}.
\emph{Advances in Cryptology --- CRYPTO '96}, LNCS 1109, 268--282, 1996.

\bibitem{ph}
S. C. Pohlig and M. E. Hellman.
\href{https://doi.org/10.1109/TIT.1978.1055817}{An improved algorithm for computing logarithms over $\mathrm{GF}(p)$ and its cryptographic significance}.
\emph{IEEE Transactions on Information Theory} 24(1), 106--110, 1978.

\bibitem{titch}
E. C. Titchmarsh.
\emph{The Theory of the Riemann Zeta-Function}, 2nd edition, revised by D. R. Heath-Brown.
Oxford University Press, 1986.

\bibitem{wolf}
S. Wolf.
\href{https://crypto.ethz.ch/publications/Wolf99.html}{\emph{Information-Theoretically and Computationally Secure Key Agreement in Cryptography}}.
Doctoral thesis, ETH Zürich, Diss. ETH No. 13138, 1999.

\bibitem{zhou}
Y. Zhou.
\href{https://arxiv.org/abs/2611.22290v1}{A little advice suffices: Diffie--Hellman is as hard as discrete logarithm}.
arXiv:2611.22290v1, 17 November 2026.

\end{thebibliography}
\end{document}